\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Exponential decay of squared correlations in Gaussian Ising spin glasses},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, Gaussian disorder, spin-glass susceptibility, cavity method, exponential decay}}
\newcommand{\E}{\mathbb E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\sech}{sech}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Exponential decay of squared correlations\\in Gaussian Ising spin glasses}
\author{Yan Ru Pei\\[2pt]\small Independent researcher\\[-1pt]\small\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}}
\date{December 13, 2026\\[2pt]\small\doi{10.5281/zenodo.25165041}}
\begin{document}
\maketitle
\begin{abstract}
For the zero-field Ising spin glass with independent standard Gaussian couplings on a finite graph with degree bound $\Delta\ge2$, we prove exponential decay of the sum of disorder-averaged squared spin correlations at distances at least $r$ whenever $(\Delta-1)\beta^2\le 0.617$. The constants are independent of the graph and the degree bound. On three-dimensional cubic boxes with free or periodic boundary conditions this includes $\beta\le 0.351$. The proof retains part of the random denominator when a spin is summed out. A weighted Cauchy--Schwarz bound on the linear Gaussian projection reduces the total weight of the resulting recursion.
\end{abstract}

\section{The bound}

Take two independent equilibrium configurations in the same disorder sample. The thermal correlation between their local overlaps $\sigma_x\tau_x$ and $\sigma_y\tau_y$ is the square of the spin correlation between $x$ and $y$. We bound the sum of these squares over distant sites by a geometric series, including on graphs with many short cycles.

Let $G=(V,E)$ be a finite loopless graph, counting parallel edges with multiplicity. Spins $\sigma_x\in\{-1,1\}$ have Gibbs weights proportional to
\[
 \exp\Big(\beta\sum_{e=xy\in E} J_e\sigma_x\sigma_y\Big),
 \qquad J_e\ \text{independent with law }N(0,1),\qquad \beta\ge 0.
\]
Write $\langle\cdot\rangle_G$ for the Gibbs expectation and $\E$ for disorder averaging. For $S\subseteq V$ put $\sigma_S=\prod_{x\in S}\sigma_x$ and $Q_G(S)=\E\langle\sigma_S\rangle_G^2$. Set
\[
 A=617/1000,\qquad \rho=998/1000,\qquad M=(e^{4A}-1)/2.
\]
\begin{theorem}\label{thm}
Suppose every degree is at most $\Delta$, where $\Delta\ge2$, and $(\Delta-1)\beta^2\le A$.
For every vertex $x$ and integer $r\ge1$,
\begin{equation}\label{eq:tail}
 \sum_{y:\,\mathrm{dist}_G(x,y)\ge r}\E\langle\sigma_x\sigma_y\rangle_G^2
 \ \le\ \frac{M}{1-\rho}\,\rho^{r-1}.
\end{equation}
\end{theorem}

In particular, with $N=|V|$ and $\sigma,\tau$ independent replicas conditional on the couplings,
\[
 R=N^{-1}\sum_x\sigma_x\tau_x,\qquad
 \chi_{\rm SG}=N\E\langle R^2\rangle_G
 =N^{-1}\sum_{x,y}\E\langle\sigma_x\sigma_y\rangle_G^2
 \le 1+\frac{M}{1-\rho}.
\]
For free cubic boxes and periodic cubes in dimension three, take $\Delta=6$. Since $5(0.351)^2=0.616005$, the overlap second moment is $O(L^{-3})$ throughout $\beta\le0.351$ on cubes of side $L$. This conclusion concerns two replicas at common disorder. It makes no claim about uniqueness for arbitrary boundary conditions.

\paragraph{Comparison with the earlier bound.}
The cavity expansion of \cite[Sec.~9.4, Lemmas 9.6 and 9.7]{review} sums out one spin, bounds its normalizing factor from below, and averages the numerator over the signs of the incident couplings. Theorem 9.8 there gives the sufficient condition $(\Delta-1)\beta^2<(\log 3)/2$ for standard Gaussians. The discussion following Theorem 9.12 gives $\beta\le0.3338$ in three dimensions using additional lattice information.

We keep the vertex deletion and the summation over the second endpoint. The change is in the integration over the incident bonds. The part of the numerator linear in these Gaussian variables is determined exactly by the single-neighbor terms. A weighted Cauchy--Schwarz inequality then recovers a definite contribution from the denominator. Only a one-dimensional Gaussian integral remains, and we bound it by rational arithmetic.

\section{The gain from the denominator}

Delete a vertex $u$ of degree $D\ge1$ and write $\mu$ for Gibbs expectation on $H=G-u$ at fixed remaining couplings. The deleted edges have other endpoints $y_1,\ldots,y_D$ and couplings $g=(g_1,\ldots,g_D)$, a fresh standard Gaussian vector. Put $s=(\sigma_{y_i})_{i=1}^D$. For $B\subseteq V(H)$, summing out $\sigma_u$ gives
\[
 \langle\sigma_u\sigma_B\rangle_G=\frac{P(g)}{\mu\cosh(\beta g\cdot s)},
 \qquad P(g)=\mu\big[\sigma_B\sinh(\beta g\cdot s)\big].
\]
Set $a=D\beta^2$, $c=12/7$, $\delta=c-1$, and, for $Z\sim N(0,1)$, define
\[
 h(a)=\left(\E\,\frac1{c-\sech^2(\sqrt a Z)}\right)^{-1}.
\]
\begin{lemma}\label{lem:projection}
With $\E_g$ denoting integration over the deleted couplings,
\begin{equation}\label{eq:gain}
 \E_g\langle\sigma_u\sigma_B\rangle_G^2
 \le c\,\E_g P^2-h(a)\,\|\E_g[gP]\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Convexity of $t\mapsto t^{-2}$ bounds the squared ratio by
$P(g)^2\mu[\sech^2(\beta g\cdot s)]$. Fix a spin pattern $s$ and put
$w=c-\sech^2(\beta g\cdot s)>0$. For every unit vector $v$,
\[
 \big(v\cdot\E_g[gP]\big)^2
 \le \E_g[wP^2]\,\E_g[(v\cdot g)^2/w].
\]
The component of $g$ along $s/\sqrt D$ is standard normal and independent of the perpendicular components. Consequently the last factor is a convex combination of $\E_g[1/w]$ and $\E[Z^2/(c-\sech^2(\sqrt a Z))]$. The latter is at most the former, since $Z^2$ increases with $|Z|$ and the reciprocal weight decreases. Thus $\E_g[wP^2]\ge h(a)\|\E_g[gP]\|^2$ for every $s$. Averaging this inequality over the spin pattern proves \eqref{eq:gain}.
\end{proof}

For $I\subseteq\{1,\ldots,D\}$ let $\partial I$ consist of the endpoints $y_i$ occurring an odd number of times in $I$. With $m_I=\mu(\sigma_{B\triangle\partial I})$, expansion of the hyperbolic sine gives
\[
 P=\sum_{|I|\ {\rm odd}}m_I\,p_I,\qquad
 p_I=\prod_{i\in I}\sinh(\beta g_i)\prod_{i\notin I}\cosh(\beta g_i).
\]
Different $p_I$ are orthogonal by sign symmetry. Only $p_{\{i\}}$ contributes to $\E_g[g_iP]$, giving $\beta e^{a/2}m_{\{i\}}$ by differentiation of the Gaussian moment generating function. Hence, after averaging \eqref{eq:gain} over the remaining disorder,
\begin{align}
 Q_G(B\cup\{u\})&\le\sum_{|I|\ {\rm odd}}\omega_D(I)\,Q_H(B\triangle\partial I), \label{eq:rec}\\
 \omega_D(I)&=c\,\E_g p_I^2-\mathbf1_{\{|I|=1\}}h(a)\beta^2e^a. \notag
\end{align}
These weights are nonnegative. Indeed $h(a)\le c$ and $\E_g p_{\{i\}}^2\ge(\E_g[g_i p_{\{i\}}])^2$. Their sum is
\begin{equation}\label{eq:mass}
 b(a)=c\,\frac{e^{2a}-1}{2}-h(a)\,a e^a,
\end{equation}
since $\sum_{|I|\ {\rm odd}}\E_g p_I^2=\E\sinh^2(\sqrt a Z)$. An isolated vertex gives zero on the left of \eqref{eq:rec}. We may also use the simpler weights $\E_g p_I^2$ at any vertex by bounding the original denominator below by one.

\section{A scalar estimate}

\begin{lemma}\label{lem:mass}
For $0\le a\le A$ we have $b(a)\le\rho$.
\end{lemma}
\begin{proof}
First we show $h(A)>0.953$. Write $F(t)=\E(1+tZ^2)^{-1}$. Since $\cosh^2 x\ge1+x^2+x^4/3$ and
\[
 c(1+x^2+x^4/3)-1=\delta(1+2x^2)(1+2x^2/5),
\]
partial fractions give
\begin{equation}\label{eq:partial}
 \frac1{h(A)}\le\frac1c\left(1+\frac{5F(2A)-F(2A/5)}{4\delta}\right).
\end{equation}

Here are rational bounds for both integrals. The identity
$(1+y^2)^{-1}=\int_0^\infty e^{-s}\cos(sy)\,ds$ and the Gaussian characteristic function give $F(t)=I_0(t)$, where
\[
 I_j(t)=\int_0^\infty s^j e^{-s-ts^2/2}\,ds.
\]
Integration by parts gives $I_0+t I_1=1$ and $I_j+tI_{j+1}=jI_{j-1}$ for $j\ge1$. Thus $F=1/(1+tR_1)$ with $R_j=I_j/I_{j-1}=j/(1+tR_{j+1})$. Replacing the positive $R_{n+1}$ by zero gives an upper bound for even $n$ and a lower bound for odd $n$, since each reciprocal reverses order. The two checks are
\[
\begin{array}{c|c|c}
 t & n & \text{bound for }F(t)\\ \hline
 617/500 &16& <5/8\\
 617/2500&5& >843/1000 .
\end{array}
\]
For integer arithmetic, start $(p,q)=(0,1)$ and, for $j=n,\dots,1$ and $t=u/v$, replace $(p,q)$ by $(jvq,vq+up)$. The final fraction is $vq/(vq+up)$. Inserting the table in \eqref{eq:partial} yields the claimed lower bound on $h(A)$.

To pass from $A$ to smaller $a$, note that $\tanh x/x$ decreases for $x>0$ by concavity of $\tanh$ there. Thus $\tanh^2(\sqrt a Z)\ge(a/A)\tanh^2(\sqrt A Z)$. The harmonic mean of a positive bounded variable $W$ bounded away from zero is increasing and concave in $W$, by
\[
 (\E W^{-1})^{-1}=\inf_{\E f=1}\E[W f^2],
\]
where equality is attained by normalizing $W^{-1}$. Apply this to $W=\delta+\tanh^2(\sqrt a Z)$ to obtain
$h(a)\ge\delta+ka$ with $k=(0.953-\delta)/A$.

It follows that $b(a)\le B(a)=c(e^{2a}-1)/2-(\delta+ka)ae^a$. This majorant increases on $[0,A]$, since
\[
 e^{-a} B'(a)=ce^a-\delta(1+a)-ka(2+a)
 \ge 1+a-(0.953-\delta)(2+A)>0.
\]
Finally $e^A>1.853$ and $e^{2A}<3.435$. For the first bound sum through degree six, and for the second sum through degree seven and bound the tail by $(2A)^8/(8!(1-2A/9))$. Hence
\[
 B(A)<\frac{12}{7}\frac{3.435-1}{2}-0.953\cdot0.617\cdot1.853<0.998 .
\]
\end{proof}

\section{Summing over endpoints}

\begin{proof}[Proof of Theorem~\ref{thm}]
Keep $x$ fixed. Start with the graph $G$ and the marked set $T=\{x\}$. In a current induced subgraph $H$ with a nonempty odd set $T$, consider the sum
\[
 \sum_{\substack{y\in V(H)\\ \mathrm{dist}_G(x,y)\ge r}} Q_H(T\triangle\{y\}).
\]
Choose $u\in T$ independently of $y$, using a fixed ordering. If $y=u$ occurs, its term is at most one. For every other $y$ use \eqref{eq:rec} with $B=(T\setminus\{u\})\triangle\{y\}$. This gives a weighted sum of the same form on $H-u$ with new marks
$(T\setminus\{u\})\triangle\partial I$. Each new set has odd size, even when two selected edges share an endpoint.

At the root use the simpler weights, whose total is at most $M$ since $\Delta\beta^2\le2A$. Every later mark has lost at least one incident edge to a deleted vertex. This is true of each newly created mark by construction and persists until deletion. Thus every later expansion has total weight at most $\rho$ by Lemma~\ref{lem:mass}. At depth $j$ each mark is within distance $j$ of $x$ in the original graph. No term with $y=u$ is counted before depth $r$. The expansion terminates because each step deletes one vertex, so the total contribution is at most $\sum_{j\ge r}M\rho^{j-1}$.
\end{proof}

The same contraction applies on a tree and on a lattice of the same maximum degree. A lattice-specific estimate could also track the extra edges lost when the expansion returns near a previously deleted vertex.

\end{document}